\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.67in,top=1.16in,centering]{geometry}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{17,48,68}
\definecolor{sea}{RGB}{13,91,102}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Inertia commutators and strong diversity},
 pdfauthor={Alexander West Templeton},
 pdfsubject={Research draft on Schinzel's strong diversity conjecture. Reserved DOI 10.5281/zenodo.25264169. CC BY 4.0},
 pdfkeywords={strong diversity, specialization, inertia, geometric monodromy, number fields}}
\usepackage{bookmark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Pone}{\PP^1}
\newcommand{\file}[2]{\href{https://github.com/Deicyde/alpoge-dec14/blob/e4d4ff2f8631c051f6ddfc27bb8e47996bd4ff92/Arithmetic/project-#1/src/Statements/#2.lean}{\texttt{#2}}}

\newcommand{\heading}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\parthead}[1]{\clearpage\section{#1}}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem*{hyp}{Rational abc}
\newcommand{\ol}{\overline}
\newcommand{\rad}{\operatorname{rad}}

\ifdefined\Decorated\fi

\newcommand{\calS}{\mathcal S}

\begin{document}
\pdfbookmark[1]{Inertia commutators and strong diversity}{title}
\noindent{\sffamily\bfseries\LARGE\color{ink}Inertia commutators and strong diversity\par}
\vspace{5pt}
\noindent{\large\color{sea}Alexander West Templeton}\hfill
{\small Research draft for review}\par
\noindent{\small
\href{https://doi.org/10.5281/zenodo.25264169}{Reserved DOI 10.5281/zenodo.25264169}\hfill
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\par
\smallskip
\noindent{\small\textbf{AI disclosure.} OpenAI's Codex, using GPT-6.3 Astra in persistent mode, primarily contributed research, code, computation and drafting.\par}
\smallskip
\begingroup
\small\linespread{1.08}\selectfont
\noindent\textbf{\color{ink}Abstract.}\enspace
Let $t$ be a finite map of degree greater than one from a smooth
projective geometrically integral curve to the projective line, all
defined over the rationals. Choose one point above each positive
integer. Suppose all finite branch values are rational and the geometric
monodromy group is nonabelian. We propose a proof that there is a set of
indices of positive lower density, depending only on $t$, such that the
points at any $r$ distinct indices in this set generate an extension of
degree at least $2^r$ over the maximal abelian extension of the
rationals. The proof uses commutators of inertia at pairs of primes to
isolate individual fibres. Combined with a theorem of Hasson and Obus,
this would establish Schinzel's strong diversity conjecture assuming
rational $abc$. For the positive radicals $\sqrt{1+\sqrt n}$, we give an
exact rank formula and use the joint Dickman law for consecutive
integers to show that the indices at which the field grows have natural
density approximately
$80.29\%$.
\par
\endgroup
\smallskip

\noindent
Write $t\colon X\to\Pone_{\Q}$ for the map, $d>1$ for its degree
and $P_n\in X(\ol\Q)$ for the point chosen over $n$.
Let $K_N=\Q(P_1,\ldots,P_N)$ and let $\Q^{\rm ab}$ denote the
maximal abelian extension of $\Q$ in $\ol\Q$.
Write $G$ for the geometric monodromy group, the group of the
Galois closure over $\ol\Q(t)$ in its faithful action on $d$ letters.
Schinzel predicts exponential growth of $[K_N:\Q]$ outside
the exceptional case in Corollary~\ref{cor:all} \cite{DZ1,DZ2,BL}.

\begin{thm}\label{th:rational}
Suppose all finite branch values are rational and $G$ is nonabelian.
There is a set $\calS$ of positive integers of positive lower density,
depending only on the map, such that
\[
        [\Q^{\rm ab}(P_n:n\in J):\Q^{\rm ab}]\ \ge\ 2^{|J|}
        \qquad\text{for every finite }J\subset\calS
\]
for every choice of the points. In particular $\log[K_N:\Q]\gg_t N$.
\end{thm}

\noindent
The proof uses classical results. Each prime may ramify in many
selected fibres. The pair occurs together only once. Theorem~\ref{th:density} gives a lower density
of at least $2\log 2-1$ for degree doublings in the original order.
Sections~\ref{sec:dihedral}--\ref{sec:wedge} treat the nested radicals.

\begin{cor}\label{cor:all}
Assume the $abc$ inequality over $\Q$. Then
$\log[K_N:\Q]\gg_t N$ unless all finite branch values are rational
and $G$ is abelian. In the exceptional case
$\log[K_N:\Q]\ll_t N/\log N$ unconditionally. If $G$ is
nonabelian the exponential lower bound also holds for
$[\Q^{\rm ab}K_N:\Q^{\rm ab}]$, and one can select a fixed set
as in Theorem~\ref{th:rational}.
\end{cor}

\noindent
The ordinary lower bound for a nonrational branch value under $abc$
is due to Hasson and Obus \cite[Thm.~2.2]{HO}.
For nonsolvable $G$, Theorem~\ref{th:sol} allows arbitrary branch
values and gives an unconditional bound even over the maximal
solvable extension of the constant field. Theorem~\ref{th:test}
gives an equivalent criterion on prime divisors of polynomial values.
\parthead{Two branch values that can interact}\label{sec:geometry}
We first fix notation for specialization and explain why one can
choose two \emph{different finite} branch values. This distinction
is central to the elementary proof of Theorem~\ref{th:rational}.
Until \S\ref{sec:abc} all finite branch values are rational.

\heading{Constants and full image}
Let $L/\Q(t)$ be the Galois closure, let $k=L\cap\ol\Q$, and
view $L/k(t)$ as a regular $G$-extension. The curve $X_k$
is still geometrically integral. The action of $G$ on its
geometric sheets is transitive and faithful, since the normal
closure after extending constants is generated by the conjugate
sheets. Write $L_n/k$ for the specialized splitting field at an
unbranched integer $n$. It contains the coordinates of all points in
the fibre, and is Galois over $k$.

For all but $o(N)$ of the integers $1\le n\le N$ the specialization
has full image $G$ over $k$. To see this apply quantitative Hilbert
irreducibility over $\Q$ to $L/\Q(t)$, discarding the finitely many
branch values \cite[Ch.~3]{Serre}. Its constant quotient is
$\Gal(k/\Q)$ and specialization respects this quotient. Restriction
to $\Gal(\ol\Q/k)$ therefore has exactly image $G$ at full parameters.
Equivalently, one can use a primitive element of $L$ and the
density-one form of Hilbert irreducibility. We retain only full
unbranched integers throughout.

For clarity, the arithmetic action is a homomorphism out of the
absolute Galois group of $\Q$. Its image at a full parameter is
the entire arithmetic monodromy group $\Gal(L/\Q(t))$, which may be
larger than $G$. The kernel of the action on $k$ then maps onto
$G$. Thus whenever we prescribe an element of $G$ at a single
retained fibre we may lift it to an automorphism of $\ol\Q$
fixing $k$. We do not assume independent lifting at two fibres.

\heading{Noncommuting generators}
Write $B=\{\beta_1,\ldots,\beta_r\}$ for the finite branch set.
Over $\mathbb C$ choose the usual loops about the punctures
of the affine line. Their images $\tau_i$ generate $G$ by the
comparison theorem, and each generates an inertia subgroup at
$\beta_i$. If infinity is branched its generator is already the
inverse of their product, up to conventions. Since $G$ is
nonabelian, two of the $\tau_i$ do not commute. Label these
$\tau_1,\tau_2$.

\heading{Which fibres a prime can move}
Write $\beta_i=a_i/b_i$ in lowest terms with $b_i>0$ and put
$F_i(X)=b_iX-a_i$. For all sufficiently large primes $p$,
and any place of $k$ over $p$, specialization inertia in $L_n/k$
is trivial unless $p\mid\prod_i F_i(n)$. If $v_p(F_i(n))=1$ it is
conjugate to $\langle\tau_i\rangle$. These are the two parts of
the specialization inertia theorem \cite[\S2.2]{Legrand}.
We explain the good-prime qualifications on the next page.
\parthead{Finding two large primes}\label{sec:primes}
Exclude the finitely many bad primes of the Galois cover, those
ramified in $k$, the denominators and collisions of the branch
values, and divisors of nonzero numerators. In particular the
valuation at any place above $p$ on a rational number equals $v_p$.
A zero branch value is covered by translating the line by a fixed
integer so all finite branch values are nonzero. Intersection
multiplicity at such a prime is exactly $v_p(F_i(n))$.
An integral $n$ cannot meet infinity. Thus the inertia assertions
of \S\ref{sec:geometry} hold with a single finite exclusion list.

\begin{lem}\label{lem:supply}
Choose a real $\alpha$ with $1/2<\alpha<e^{-1/2}$. Among
$X\le n<2X$ for large $X$, at least
\[
          \bigl(2\log(1/\alpha)-1-o(1)\bigr)X
\]
full unbranched integers have two distinct primes
$p_n,q_n\in(X^\alpha,X]$ with
$v_{p_n}(F_1(n))=v_{q_n}(F_2(n))=1$.
\end{lem}
\begin{proof}
For either form and any such prime, the number of $n$ with
$p\mid F_i(n)$ is $X/p+O(1)$ as $p\nmid b_i$. There is at most
one such prime for a given $n$ and form. Indeed two would give
$|F_i(n)|>X^{2\alpha}$, impossible since
$0<|F_i(n)|\ll_t X$. The same inequality rules out a square.
Consequently each of the two sets has size
\[
 X\sum_{X^\alpha<p\le X}\frac1p+O(\pi(X))
               = X\log(1/\alpha)+o(X)
\]
by Mertens' estimate for the sum over primes. Intersection costs
at most the size $X+O(1)$ of the ambient interval in the
inclusion-exclusion lower bound. A common prime for both forms
would divide the fixed nonzero integer $b_2a_1-b_1a_2$.
Finally remove the non-full integers.
\end{proof}

\noindent
Call the integers from the lemma \emph{candidates}. Say that a
positive integer $m$ is hit by the pair attached to a candidate $n$
if both $p_n$ and $q_n$ divide $\prod_i F_i(m)$. In particular $n$
is hit by its own pair. For a fixed pair, the hit integers lie
in at most $r^2$ residue classes modulo $p_nq_n$, by the Chinese
remainder theorem. The product exceeds $X^{2\alpha}$. Thus there
are at most $r^2$ hits in the entire interval $[1,2X)$ for
large $X$. Hits much farther out require an additional argument.

\heading{Why two primes}
For rational linear forms an individual large prime need not
distinguish even a small fraction of the fields. Indeed the
available primes up to a constant times $X$ number only
$O_t(X/\log X)$. A pair allows us to use a modulus larger than
the whole block while retaining a positive proportion of indices.
\parthead{One set for all cutoffs}\label{sec:block}

\begin{lem}\label{lem:independent}
There is a set $\calS$ of candidates of positive lower density
such that no member is hit by the pair of any other member.
\end{lem}
\begin{proof}
Put $\eta=(2\log(1/\alpha)-1)/2>0$. For large $X$ we have at
least $\eta X$ candidates in $[X,2X)$. Choose an integer $R>2$
with $3r^2/(R-1)<\eta/4$. Use the blocks
\[
                    [X,2X),\qquad X=R^j,\quad j\ge j_0,
\]
starting so late that all estimates hold and
\[
            r^2\sum_{i\ge j_0}(R^i)^{1-2\alpha}<\eta/4.
\]
We first discard current candidates whose pairs hit earlier
selected indices $m$. A single $m$ from an earlier block can
have at most $r$ different prime divisors above $X^\alpha$ in
$\prod_i F_i(m)$, at most one per factor, by the same size
argument. For each ordered pair of these primes, the two
congruences on $F_1(n)$ and $F_2(n)$ determine at most one current
$n$, since the modulus exceeds $X$. This removes at most $r^2$
current candidates per earlier member.

In the other direction each earlier member from
$[Y,2Y)$ can hit at most $r^2(1+X/Y^{2\alpha})$ current integers.
There are at most $Y$ earlier members in that block.
Both directions together therefore remove at most
\[
  2r^2\sum_{i=j_0}^{j-1}R^i+
     Xr^2\sum_{i=j_0}^{j-1}(R^i)^{1-2\alpha}<\eta X/2 .
\]
Within the remaining set draw an edge for each conflict between
distinct indices, oriented from the owner of the pair to the
integer hit. Outdegree is at most $r^2-1$ since a pair hits its
owner. Every induced subgraph thus has a vertex of undirected
degree at most $2r^2-2$. Repeatedly select such a vertex and remove
it and its neighbours, retaining at least
$\rho X$ members where $\rho=\eta/(2(2r^2-1))$.

The construction never changes earlier choices. For large $N$
the last completed block has $X>N/(2R)$, up to the harmless
integer endpoint convention. Its members alone give positive
lower density.
\end{proof}

\noindent
For a single cutoff one can omit the block argument and work only
in $[N/2,N)$. The extra step gives separation from all other
members of the same infinite set. For any finite list in which
each index hits itself and at most $b-1$ others, the theorem
\texttt{selection} in \texttt{Selection.lean} proves the retention
factor $1/(2b-1)$ without assuming any bound on incoming edges.
\parthead{Separating fibres by commutators}\label{sec:comm}
For each $m\in\calS$ fix an identification
$\Gal(L_m/k)\simeq G$ coming from a point of the specialized
Galois torsor. Write $\sigma_m$ for the restriction of an
element $\sigma\in\Gamma_k=\Gal(\ol\Q/k)$ to this field.

\begin{lem}\label{lem:isolate}
For each $n\in\calS$, the image in $\Gal(L_n/k)$ of the subgroup
of $\Gamma_k$ fixing $k^{\rm ab}$ and every $L_m$ with
$m\in\calS\setminus\{n\}$
contains the nontrivial normal closure of $[\tau_1,\tau_2]$ in $G$.
\end{lem}
\begin{proof}
Choose inertia elements $\sigma,\tau$ at places over $p_n,q_n$.
We can arrange $\sigma_n=\tau_1$ and $\tau_n=\tau_2$. In fact
absolute inertia maps onto inertia in the finite Galois field.
At each prime the image is conjugate to the required cyclic group
by the valuation-one calculation. Select a preimage of the desired
generator up to conjugacy, then conjugate in $\Gamma_k$ using
surjectivity at $n$. These two choices are independent.

For any $m\ne n$ in $\calS$, at least one of these primes does
not divide $\prod_i F_i(m)$. Its inertia acts trivially on $L_m$.
Conjugating cannot change triviality, since $L_m/k$ is Galois.
Consequently the commutator $\sigma\tau\sigma^{-1}\tau^{-1}$
fixes every such field, and has image $[\tau_1,\tau_2]$ at $n$.
It fixes the maximal abelian extension $k^{\rm ab}$ as well.
The subgroup fixing these fields is normal. Its image at $n$
is normal too, since specialization is full there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rational}]
A nontrivial normal subgroup of a faithful transitive permutation
group has no point fixed by the whole subgroup. Its fixed set is
invariant and cannot be the entire set. Thus for \emph{each}
choice of $P_n$ some element fixing all the other selected fields
moves $P_n$. This does not require a single commutator to move
every sheet.

Order any finite $J\subset\calS$ and adjoin its chosen points one
at a time over $k^{\rm ab}$. Each step has degree at least two by
the lemma, so the final relative degree is at least $2^{|J|}$.
Since $\Q^{\rm ab}\subset k^{\rm ab}$, decreasing the base to
$\Q^{\rm ab}$ or $\Q$ can only increase this degree. Taking
$J=\calS\cap[1,N]$ gives the exponential bound.
\end{proof}

\noindent
More precisely, let $U$ be that normal closure and $a$ its orbit
size on the letters. This size is independent of the letter by
normality. Each relative degree is at least $a$, giving $a^{|J|}$.
If $G$ is nonabelian simple then $U=G$, the lower bound is
$d^{|J|}$ and the selected Galois fields are jointly linearly
disjoint over $k$ even after extending scalars to $k^{\rm ab}$.

\heading{A check in Lean}
In \texttt{Separation.lean}, \texttt{Actions.isolate} proves the
conjugation argument in a family of transitive actions.
The theorem \texttt{orbit\_injection} constructs a different
conjugate tuple for every bit pattern by multiplying the isolated
actions. This checks the permutation argument assuming the two
elements at each index commute off that index. The arithmetic
construction and the interpretation as field degrees remain on paper.
\parthead{A larger set by taking the indices in order}\label{sec:triangular}

The proof above isolates a field from infinitely many others, both
earlier and later. For a lower bound on degrees it is enough to
separate it from all earlier fields. This gives a numerical constant.

Call two distinct finite branch values an \emph{active pair} if
independently conjugating their inertia groups in $G$ can give
noncommuting subgroups. Among active pairs $a<b$ take one minimizing
$b-a$, breaking ties by the smallest $a$. Write $P^+(h)$ for the
largest prime divisor of $|h|$, with $P^+(\pm1)=1$, and $F_c$ for
the primitive linear form vanishing at $c$ with positive leading
coefficient.

\begin{thm}\label{th:density}
Keep the hypotheses of Theorem~\ref{th:rational}. At a set of
indices $n$ of lower density at least $2\log 2-1$ the degree
at least doubles on adjoining $P_n$ over $k^{\rm ab}$ and
\emph{all} earlier point fields, for any choices of points.
One may take every sufficiently large full unbranched $n$ with
\[
  p=P^+(F_a(n)),\quad q=P^+(F_b(n)),\qquad
  v_p(F_a(n))=v_q(F_b(n))=1,\qquad pq>C n
\]
for some fixed $C$ depending only on the map.
\end{thm}
\begin{proof}
Take $C$ so large that $p,q$ must be distinct good primes,
since each form is $O_t(n)$ and common primes divide a fixed
determinant. Also omit primes ramifying in any branch fibre,
and primes in fixed denominators. Increase $C$ to exceed the size
bounds below. Choose absolute inertia elements at these primes
as in Lemma~\ref{lem:isolate}, with images generating noncommuting
inertia groups at $n$.

At an earlier unbranched $1\le m<n$, noncommuting images would
require $p\mid F_c(m)$ and $q\mid F_d(m)$ for some finite branch
values. They cannot be equal since $0<|F_c(m)|<pq$. The pair
$c,d$ must then be active. The number
\[
             (b-a)(m-c)-(d-c)(n-a)
\]
after clearing fixed denominators is divisible by both $p$ and
$q$, by reduction at the two primes. Its absolute value is
$O_t(n)$, hence strictly below $pq$. Thus
$m=c+(d-c)(n-a)/(b-a)$. For large $n$, negative slope or slope
greater than one is impossible, uniformly over this finite list.
A positive slope below one contradicts minimality. For slope one,
$c\ge a$ by the tie rule, forcing $m\ge n$.

The commutator therefore fixes every earlier fibre, even without
fullness there. Its conjugates give the required degree as before.
Finally for each form the primes $\sqrt{C N}<p\le N$ cover
$(\log 2+o(1))N$ indices up to $N$, by the calculation of
Lemma~\ref{lem:supply}. Each such prime is the largest, with
multiplicity one. Intersect the two sets and discard non-full
indices. This proves the density bound.
\end{proof}

\parthead{A dihedral example over the abelian closure}\label{sec:dihedral}
Suppose there are exactly two finite branch values, both rational,
and $G$ is nonabelian. The two inertia generators generate $G$.
Killing their commutator makes the group abelian, so the normal
closure in Lemma~\ref{lem:isolate} is exactly $G'=[G,G]$.
For each finite $J\subset\calS$, writing $L_J$ for the compositum
of the $L_n$ with $n\in J$, we have
\[
   \Gal(k^{\rm ab} L_J/k^{\rm ab})\ \simeq\ \prod_{n\in J}G'.
\]
Indeed every restriction lies in $G'$ since the fixed field of
$G'$ in $L_n$ is abelian over $k$. Conversely the lemma gives
each factor independently, with every other restriction trivial.

\heading{Nested square roots}
Take $X=\Pone$ and $t=(x^2-1)^2$. The finite branch values are
$0,1$. Over $\ol\Q(t)$, first adjoin $s$ with $s^2=t$. Then
$1+s,1-s$ are independent modulo squares in $\ol\Q(s)$, by their
simple zeros at different points. Adjoin roots
\[
                u^2=1+s,\qquad v^2=1-s .
\]
Independent sign changes and the swap of $u,v$ give the dihedral
group of order eight. The same computation over $\Q$ gives the
same degree and group. In particular $k=\Q$.
The derived subgroup is the central involution together with the
identity, acting by simultaneous sign change.

For all $n$ in one set of positive lower density, the full fields
over $\Q^{\rm ab}$ are consequently independent quadratic fields.
Each is generated by \emph{any} one of the four roots. In particular
for arbitrary choices of square roots and every finite
$J\subset\calS$,
\[
  \left[\Q^{\rm ab}\left(\sqrt{1+\sqrt n}:n\in J\right):
                        \Q^{\rm ab}\right]=2^{|J|}.
\]
Equivalently the classes of $1+\sqrt n$ for $n\in\calS$ are linearly
independent modulo squares of $(\Q^{\rm ab})^\times$.
The choice of sign of $\sqrt n$ has no effect since $1-n$ has
a square root in $\Q^{\rm ab}$.

\noindent
This group illustrates why the two primes are useful.
All quadratic subfields are lost on extending the base to
$\Q^{\rm ab}$. The central involution that survives arises from a
commutator. A criterion requiring a prime to divide the group
order exactly once cannot apply here, even on a nonabelian quotient.
\heading{A finite test}
For $n=1028$, take $257\mid n$ and $79\mid n-1$.
The first prime also hits $1285$ and the second hits $1186$.
In a four-block computation \texttt{pairs.py} retained $153325$
indices, including these three. In $143686$ cases both primes
occurred elsewhere, yet each pair hit only its own index.
This tests the distinction used in the proof.

\parthead{An exact growth rate for two branch values}\label{sec:rate}

There is a matching upper bound for groups of nilpotency class
two. Assume the only finite branch values are $a<b$, both rational,
and the nontrivial commutator subgroup $G'$ is central. As $G$ is
generated by two inertia generators, $G'$ is cyclic, generated by
their commutator. Put $h=|G'|$. A central element fixing one letter
fixes every letter, so $G'$ acts freely. Define
\[
    M(N)=\#\{1\le n\le N:\ F_a(n)F_b(n)\ne0,\quad
                          P^+(F_a(n))P^+(F_b(n))>n\}.
\]

\begin{thm}\label{th:two}
For every choice of the points, uniformly as $N\to\infty$,
\[
      \log_h [E K_N:E]=M(N)+
          O_t\left(\frac{N\log\log N}{\log N}\right)
       \qquad (E=\Q,\ \Q^{\rm ab},\ k^{\rm ab}).
\]
Moreover the indices with product $>n$ have a fixed subset,
losing at most the indicated error up to each $N$, whose chosen
points give degree exactly $h^{|J|}$ over $k^{\rm ab}$ for
every finite subset $J$.
\end{thm}

\heading{Lower bound}
Use the indices from Theorem~\ref{th:density}, dropping the
fullness requirement. At any unbranched $n$ the specialization map
still has image in $G$ after choosing a sheet of the Galois cover.
With multiplicity one, the two inertia images are conjugates
of generators of the two cyclic inertia groups. In a group of
class two their commutator generates $G'$ regardless of conjugation
or choice of generators. Indeed it is the original commutator
raised to a power prime to $h$, since $h$ divides both generator
orders. Thus the whole $G'$ can act at this index while fixing
earlier fields. Conversely only $G'$ can act over $k^{\rm ab}$
since the quotient $G/G'$ is abelian. Freeness gives the exact
factor $h$ even after adjoining all earlier points.

Changing the product threshold from $n$ to $Cn$ loses at most
$O_t(N\log\log N/\log N)$ indices. Omit small primes as below
so the two largest primes are distinct. For fixed $p,q$ with
$n<pq\le Cn$, the index lies in a single class modulo $pq$ and
is therefore unique. The number of ordered prime pairs with $pq\le CN$ is of
the indicated order at most. Sum $\pi(CN/p)$ for $p\le\sqrt{CN}$
and allow either orientation.

For either form the largest prime being at most $(\log N)^2$
costs at most
\[
 \ll_t N^{3/4}\prod_{p\le(\log N)^2}(1-p^{-3/4})^{-1}
            \le N^{3/4}\exp(O_t(\sqrt{\log N})),
\]
by majorizing the count of smooth values by the sum of
$(C'N/m)^{3/4}$ over such positive integers $m$. Larger primes
occurring at least twice cost $O_t(N/\log^2 N+\sqrt N)$ by summing
$O(N/p^2+1)$ up to $O_t(\sqrt N)$. This proves the claimed loss.

\clearpage
\heading{Upper bound}
Omit the finitely many branched indices throughout, at bounded
cost. Let $H$ be the image of $\Gamma_k$ in the product of the
specialization groups for all other $n\le N$. It is a subgroup
of a power of $G$. It has class at most two and exponent dividing
the fixed integer $e=\exp G$. The image of
$\Gal(\ol\Q/k^{\rm ab})$ is $H'$, since the maximal abelian
quotient of $H$ cuts out exactly the intersection with $k^{\rm ab}$.

The abelianization $H/H'$ can be generated by the images of one
tame inertia generator per place above each good prime $p\ll_t N$,
together with $O_t(1)$ more elements. Indeed imposing triviality
of all these inertias leaves an abelian quotient of exponent
dividing $e$ unramified outside a fixed finite set. The maximal
such extension is finite. To see this, adjoin $\mu_e$ and enlarge
the exceptional set to include the primes dividing $e$. Kummer
theory reduces the assertion to finiteness of the classes modulo
$e$-th powers whose valuations outside that set are multiples
of $e$. This follows from finiteness of the ideal class group of
the ring of $S$-integers and finite generation of its units.
Thus $\log|H/H'|\ll_t N/\log N$.

Project $H'$ onto just the coordinates with
$P^+(F_a(n))P^+(F_b(n))\le n$. Since commutation is bilinear on
the abelianization in a class-two group, this projection is
generated by the images of the pairwise commutators of the listed
lifts. Those involving an extra element or two places over the
same prime cost $O_t(N/\log N)$ generators. At two different
good primes the image can be nontrivial only if the primes hit
\emph{different} branch values at some such $n$. Two conjugates
of the same cyclic inertia group commute elementwise because
conjugation changes elements by central factors. Consequently
$pq\le n\le N$. There are only $O_t(N\log\log N/\log N)$ such
pairs of places by the preceding prime count.

Each generator has order at most $h$. The remaining $M(N)$
coordinates contribute at most a factor $h$ each. Together
with the abelianization this bounds $|H|$ by $h^{M(N)}$ times
$h$ to the stated error. It bounds $[K_N:\Q]$ as well up to
the fixed factor $[k:\Q]$ and the omitted fibre degrees.
The lower bound over the largest base and upper bound over
the smallest finish the proof of Theorem~\ref{th:two}.\hfill$\square$

\heading{Why the upper bound needs the group hypothesis}
The lower bound used a single commutator. For the upper bound
we needed the commutator map to factor through the abelianization
in both variables. A bound on pairs alone need not account for
longer iterated commutators in a general group.

\clearpage
\subsection*{Consecutive values and the Dickman distribution}

Suppose now that the two finite branch values are $0,1$, as in
\S\ref{sec:dihedral}. Let $\rho$ be the Dickman function,
equal to one on $[0,1]$ and satisfying
$u\rho'(u)=-\rho(u-1)$ for $u>1$. Put $F(x)=\rho(1/x)$
for $0<x\le1$ and $F(0)=0$.

\begin{cor}\label{cor:joint}
Using the joint Dickman law \cite[Thm.~1]{JD}, in
Theorem~\ref{th:two} we have
\[
    \lim_{N\to\infty}\frac{\log_h[E K_N:E]}{N}
       =\kappa=2\log 2-(\log 2)^2
          -2\int_2^\infty\frac{\rho(u)}{u(u-1)}\,du .
\]
Here $0.8028890<\kappa<0.8028897$. For $t=(x^2-1)^2$ this means
$[\Q(\sqrt{1+\sqrt n}:1\le n\le N):\Q]=2^{(\kappa+o(1))N}$.
There is a fixed set of natural density $\kappa$ giving independent
quadratic extensions over $\Q^{\rm ab}$. No such set has larger
upper density.
\end{cor}

\begin{proof}
With $m=n-1$ the joint law gives independent limiting variables
$U,V$ with continuous distribution function $F$ for
$\log P^+(m)/\log m$ and $\log P^+(m+1)/\log m$. Changing both
denominators to $\log n$ has vanishing effect. The line $U+V=1$
has measure zero. Hence $M(N)/N\to\Pr(U+V>1)$.
Since $F(x)=1+\log x$ on $[1/2,1]$, symmetry gives
\[
  \Pr(U+V\le1)=F(1/2)^2+2\int_{1/2}^1 F(1-x)\frac{dx}{x}.
\]
Use $u=1/(1-x)$ in the integral. The assertions on independence
and optimal density follow from both bounds of Theorem~\ref{th:two}.
\end{proof}

\heading{An enclosure using integers}
The identity $u\rho(u)=\int_{u-1}^u\rho(v)\,dv$ for $u\ge1$
follows by differentiation. With $r_i=\rho(i/M)$ and $i>M$,
monotonicity therefore gives
\[
 \frac{\sum_{j=i-M+1}^{i-1}r_j}{i-1}
      \le r_i\le \frac{\sum_{j=i-M}^{i-1}r_j}{i}.
\]
The file \texttt{dickman.py} propagates these bounds with outward
rounding at scale $10^{18}$ and $M=10^6$. It integrates by lower
and upper rectangles up to $11$, then uses the upper bound
$\rho(11)/10$ for the remaining integral. For $\log 2$ it sums
the first $25$ terms of $2\operatorname{arctanh}(1/3)$ and bounds the
tail geometrically. This verifies the displayed enclosure. We use
the joint law as a separate input. Theorem~\ref{th:two} itself
requires neither it nor $abc$.

\parthead{Exact degrees of the nested radicals}\label{sec:wedge}

For the dihedral example we can compute the degree at \emph{every}
cutoff. Let $V=\Q^\times/\Q^{\times2}$ with basis the sign $-1$
and all primes. Use brackets for classes. For $n\ge2$ put
\[
            w_n=[n]\wedge[1-n]\quad\text{in }\bigwedge^2_{\F_2}V.
\]
Write $u_n=\sqrt{1+\sqrt n}$ using positive real square roots.
The four choices are $\pm u_n$ and $\pm v_n$ with
$v_n=i\sqrt{n-1}/u_n$. Let $\delta_n=0$ for the first pair and
$\delta_n=1$ for the second. At $n=1$ allow any root.

\begin{thm}\label{th:wedge}
For $N\ge2$, let $r_N$ be the rank of $w_2,\ldots,w_N$ and
$r_N(\delta)$ the rank of $(w_n,\delta_n)$ in the direct sum with
one copy of $\F_2$. For the chosen roots,
\[
 \log_2[\Q^{\rm ab}K_N:\Q^{\rm ab}]=r_N,\qquad
 \log_2[K_N:\Q]=\pi(N)+r_N(\delta).
\]
The first formula also holds for any finite subset of the indices,
taking the rank of just its rows.
\end{thm}

\begin{proof}
Put $F=\Q(\sqrt p:p\le N)$ and $L=F(i,u_2,\ldots,u_N)$.
Then $F\subset K_N$ by squaring the chosen roots at prime indices.
Also $L=K_N(i)$ is Galois over $\Q$ since it contains the other
roots. It includes all possibilities at index one. Let $H$ be
its Galois group. Write $\alpha_n,\beta_n$ for the sign characters
on $\sqrt n$ and $u_nv_n=\sqrt{1-n}$. On $(u_n,v_n)$ the group
acts by signed permutations of two entries. The swap bit is
$\alpha_n$ and the parity of sign changes is $\beta_n$.

In this group of eight signed permutations a swap and one sign
change have commutator the simultaneous sign change. That element
is central, and the two bits give the quotient by it. Thus each
$[\sigma,\tau]$ acts by simultaneous sign change with exponent
\[
    \alpha_n(\sigma)\beta_n(\tau)+
       \alpha_n(\tau)\beta_n(\sigma)\in\F_2.
\]
The formula also holds for proper specialization subgroups.
This is exactly evaluation of $w_n$ at the two sign patterns on
$F(i)$. All patterns occur by independence of $-1$ and the primes
modulo squares and surjectivity of restriction. Taking pairs of
dual basis vectors recovers every column of the matrix with rows
$w_n$. Its column space identifies with $H'$, because commutators
generate $H'$ and act faithfully there through these signs.
Consequently $|H'|=2^{r_N}$. Projection onto any subset of the
coordinates gives the corresponding rank. Over $\Q^{\rm ab}$
the image is precisely $H'$, proving the first formula.

\clearpage
It remains to check that $F(i)$ accounts for all abelian subfields
of $L$. The kernel of $H\to\Gal(F(i)/\Q)$ acts by simultaneous
signs in each coordinate, hence has exponent dividing two.
Each dual basis element in this quotient has a lift of order two.
In fact on each coordinate it changes at most one of $\sqrt n$
and $\sqrt{1-n}$, by coprimality of $n,n-1$ and positivity of
$n$. Signed permutations with at most one of the two bits set
square to the identity. Thus $H/H'$ is generated by involutions
and is elementary abelian.

Only primes $\le N$ can ramify in $L$, by the discriminants of
the polynomials $(X^2-1)^2-n$ for $2\le n\le N$ and of the
quadratic generators. Every quadratic subfield therefore lies in
$F(i)$, since its squarefree radicand can use only the sign and
those primes. We conclude that $L^{H'}=F(i)$ and
$[L:\Q]=2^{\pi(N)+1+r_N}$.

If $\delta$ is in the column space, take an element of $H'$
acting by exactly those signs. Composing with complex conjugation
gives an element fixing the chosen roots and negating $i$. Thus
$[L:K_N]=2$. Conversely any element fixing the chosen roots and
negating $i$ fixes $F$, and composing with complex conjugation
produces an element fixing $F(i)$ with signs $\delta$. If the extra
column raises the rank, no such element exists and $K_N=L$.
This proves the rational formula.
\end{proof}

\heading{Two finite checks}
For $N=4$ the ranks for the positive choices start with two
independent rows at $2,3$ and a zero row at $4$. The degree is
$16$. Choosing $i$ at $4$ instead gives degree $32$.
At $10$ the relation $w_{10}=w_2+w_5$ holds since $1-10=-9$.
In particular $u_{10}$ already lies in $\Q(u_2,u_5)$.
Here one can check directly, by squaring, that
\[
                  2u_2u_5u_{10}=4+3\sqrt2+\sqrt{10}.
\]
The compositum computation in \texttt{nested.gp} checks both examples.

\heading{A canonical set}
Keep $n\ge2$ exactly when $w_n$ increases the rank of the
preceding rows. This set has the largest possible number of
independent indices in \emph{every} initial interval. Its counting
function is $r_N$. The estimate of Theorem~\ref{th:two} and the
joint law in Corollary~\ref{cor:joint} give it natural density
$\kappa$. Computing ranks only uses factorizations of consecutive
integers and binary linear algebra. At $N=500000$, \texttt{wedges.py} gives rank $414415$ and
$\pi(N)=41538$, so the degree for positive roots is $2^{455953}$.
The check in \texttt{signs.py} chooses its pivots differently and
agrees at every index.

\heading{What if all ordinary square roots are free?}
Let $E=\Q(\sqrt m:m\ge1)$, with all roots positive. Since
$F\subset E\subset\Q^{\rm ab}$, the positive choices give
$2^{r_N}\le[E K_N:E]\le[K_N:F]=2^{r_N}$. Exactly $r_N$ signs
can therefore be changed while fixing $E$ and all earlier entries.
Over $\Q$ the same indices from $n=2$ on enlarge the field.
Each prime index $p$ adds the column $(-1,p)$. At composite
indices only the rank can change.

\parthead{When a branch value is nonrational}\label{sec:abc}

\begin{hyp}
For every $\varepsilon>0$ there exists $C_\varepsilon$ such that
$c\le C_\varepsilon\rad(abc)^{1+\varepsilon}$ whenever $a,b,c$ are
positive integers, $a+b=c$ and $\gcd(a,b)=1$. Here $\rad$ is the
product of distinct prime divisors.
\end{hyp}

\heading{A nonrational finite branch value}
For the ordinary lower bound in
Corollary~\ref{cor:all} see \cite[Thm.~2.2]{HO}. We detail the reduction to keep track of
the point choices. Let $F$ be a primitive irreducible integral
polynomial of degree at least two defining such a branch orbit.
By \cite[Lemma~2.1]{HO} under rational $abc$, there are $\gg_t N$
primes $p>N$ for which $v_p(F(n))=1$ for some $1\le n\le N$.
The key input for degree at least three is Granville's estimate
\cite[Thm.~8]{Granville} applied to the homogenization with
one range of length one. In degree two or three this use of
$abc$ can already be avoided \cite[Thm.~2(b)]{DZ1}.
Section~\ref{sec:rad} gives a direct route for all higher degrees.

Enlarge $k$ once to contain all branch values. Full image over
this enlarged field still fails only $o(N)$ times, by applying
the same specialization argument to the compositum with the
larger constant field. Discard all branch indices and non-full
parameters. This loses only $o(N)$ primes since each nonzero
value of $F$ has boundedly many prime divisors above $N$.
Each remaining prime gives nontrivial inertia at a corresponding
index. Indeed the linear factors of $F$ are distinct modulo
every place over $p$ for large $p$, and exactly one meets the
parameter with valuation one. Choose one prime for each of
$\gg_t N$ different indices.

Each chosen prime can ramify at only boundedly many indices
in $[1,N]$. A product of fixed integral minimal polynomials of
the finite branch values has boundedly many roots modulo $p>N$.
The bounded-outdegree argument of \S\ref{sec:block} gives
$\gg_t N$ indices at which the corresponding prime ramifies
only there among those selected. Use one inertia element instead
of the commutator in \S\ref{sec:comm} to obtain the lower bound
for arbitrary point choices.

\heading{Strengthening the base}
Suppose $G$ is nonabelian. If a finite nonrational branch value
has noncentral inertia, take its orbit in the preceding argument.
All the conjugate branch values also have noncentral inertia since
the cover before extension of constants is defined over $\Q$.
At the chosen index take the commutator of the inertia generator
with a lift of some element of $G$ not centralizing it. This
retains nontriviality there, fixes all other selected fields and
fixes $k^{\rm ab}$. Apply the argument in \S\ref{sec:comm}.

If all nonrational inertia is central, two finite rational branch
generators must fail to commute. Run \S\S\ref{sec:geometry}--\ref{sec:comm}
with only rational branch values in the hit test. At a missed prime,
inertia in any other selected field is trivial or central, which
still kills the commutator. This case needs no $abc$.

\parthead{A fixed set with nonrational branch values}\label{sec:fixed}

\begin{prop}\label{prop:strong}
Assume rational $abc$. For every nonabelian $G$ the conclusion
of Theorem~\ref{th:rational} holds, including the single set
$\calS$ and the base $\Q^{\rm ab}$. It holds without $abc$ if
some noncentral inertia lies over a branch value of degree two
or three, or if all nonrational branch inertia is central.
\end{prop}

\noindent
The central case was covered in \S\ref{sec:abc}. Suppose therefore
that $\beta_1$ is a nonrational branch value with noncentral inertia.
Choose the branch loops so that $\tau_1$ generates that inertia.
Some other finite branch generator $\tau_2$ fails to commute with
$\tau_1$. Their branch values may be conjugate. Keep the enlarged
constant field $k$, which is Galois over $\Q$. Write $F_i$ for
the primitive irreducible polynomial of $\beta_i$ and $F$ for the
product of the distinct finite branch polynomials. Set $r=\deg F$.

\heading{Large primes}
For every large $X$ the argument in \S\ref{sec:abc} gives at least
$\eta X$ full, unbranched $n\le X$ with some prime $p_n>X$ and
$v_{p_n}(F_1(n))=1$, for a fixed $\eta>0$. By dropping the first
$\delta X$ integers, with $\delta=\eta/4$ and $\eta\le1$, we may
work inside $[\delta X,X]$.

\heading{Smaller primes}
Let $0<\lambda<1/4$ be a fixed constant to be chosen. For
$X^\lambda<q\le X^{1/4}$ prime put
$\nu(q)=\#\{a\bmod q:F_2(a)=0\bmod q\}$. Set
\[
       Z(n)=\sum_q {\bf1}_{q\mid F_2(n)},\qquad M=\sum_q\nu(q)/q .
\]
Counting residue classes for one prime and for two different primes
gives, over $1\le n\le X$ with $X$ integral,
\[
 \frac1X\sum_{n\le X}(Z(n)-M)^2\le M+o(1).
\]
Indeed individual errors are $O_t(1/X)$ after averaging, and there
are $O(X^{1/2})$ ordered prime pairs. The main terms for distinct
primes cancel by the Chinese remainder theorem. For fixed $\lambda$,
$M$ is bounded and
$M\ge [k:\Q]^{-1}\log(1/(4\lambda))+o(1)$ by counting only
completely split primes, using Chebotarev and partial summation.
Thus choosing $\lambda$ sufficiently small makes the proportion
with $Z=0$ less than $\eta/4$ for all large $X$.
The proportion for which any $q^2\mid F_2(n)$ is
$O_t(\sum_{q>X^\lambda}q^{-2}+X^{-3/4})=o(1)$ by Hensel's lemma.

\clearpage
\noindent
At least $\eta X/4$ candidates remain in each block. Give each
one a prime $q_n$ from this smaller range with
$v_{q_n}(F_2(n))=1$. Enlarge the starting block to exclude bad
primes. At $p_n$ choose a place of $k$ at which $n$ meets
$\beta_1$. This is possible because some conjugate meets $n$
at any place above $p_n$, and $k/\Q$ is Galois. Do the same at
$q_n$ for $\beta_2$. These independent choices ensure the prescribed
inertia groups, even when $F_1=F_2$.

\heading{Checking conflicts}
A hit means $p_n q_n\mid F(m)$. The modulus exceeds $X^{1+\lambda}$.
Thus a pair hits at most $r^2$ current integers. For $1\le m<X$
from earlier blocks, $0<|F(m)|\ll_t X^r$, so $F(m)$ has at most
$(r+1)/\lambda$ prime divisors above $X^\lambda$. Each ordered pair
of them gives at most $r^2$ current candidates, by the two root
conditions and the size of the modulus. Hence a fixed earlier
member can be hit by at most $C=r^2((r+1)/\lambda)^2$ current
candidates. Its own pair from a block of size $Y$ hits at most
$r^2(1+X/Y^{1+\lambda})$ current integers.

Take $X=R^j$ with $R>1/\delta$ an integer. The total discarded
in both directions due to previous choices is bounded by
\[
 X\left(\frac{C+r^2}{R-1}
            +r^2\sum_{i\ge j_0}R^{-i\lambda}\right).
\]
Choose $R$, then $j_0$, so this is less than $\eta X/8$.
The same bounded-outdegree selection as in \S\ref{sec:block}
now gives one set of positive lower density. Lemma~\ref{lem:isolate}
and its proof apply without further changes. The large-prime step
is unconditional for degrees two and three, as noted in
\S\ref{sec:abc}. This proves Proposition~\ref{prop:strong}.\hfill$\square$

\heading{The exceptional case of Corollary~\ref{cor:all}}
If $G$ is abelian of exponent $e$ and every finite branch value
is rational, Kummer theory over a fixed larger number field
containing $\mu_e$ expresses the cover inside a compositum of
extensions by $(t-\beta_i)^{1/e}$ \cite{DZ2,BL}. Indeed in each
Kummer equation the divisor away from the branch set is divisible
by $e$. On the affine line factor the radicand as a rational
function. At each finite zero or pole outside the branch set
its exponent is divisible by $e$, so remove the corresponding
$e$-th power. Adjoin the finitely many constant radicals once.
For unbranched $1\le n\le N$ it now suffices to adjoin $e$-th
roots of the signs, denominators and prime divisors of the
nonzero $b_i n-a_i$. These primes are $\ll_t N$. The finitely
many exceptional fibres have bounded total degree, independent
of $N$. Thus $[K_N:\Q]\ll_t e^{\pi(C_t N)}$ for a fixed $C_t$,
proving the upper bound of Corollary~\ref{cor:all}.

\parthead{Two different branch orbits}\label{sec:orbits}

We give a second classical argument that needs no degree bound.
It is enough that two noncommuting generators come from
\emph{different} orbits under $\Gal(\ol\Q/\Q)$. The main obstacle
is to arrange that two primes have product greater than the
length of the interval. We use a small power of $X$ for one prime
and a prime near the top of $[1,X]$ for the other.

\begin{lem}\label{lem:second}
Let $B\in\Z[T]$ be nonconstant and separable and let $e\ge2$.
For fixed $0<\lambda<1/4$, the number of $n\le X$, $n\ge1$,
with $B(n)\ne0$ for which
\[
           e\mid v_q(B(n))\quad\text{for all primes }q>X^\lambda
\]
is at most $O_{B,e}(\lambda^2 X)+o_{B,e,\lambda}(X)$.
\end{lem}
\begin{proof}
Put $d=\deg B$ and
\[
         W(n)=\sum_{q\le X^\lambda,\ q\mid B(n)}\log q
\]
with the sum over primes. The number of roots modulo $q$ is at
most $d$ outside a fixed finite set. On expanding the square,
count one residue condition on the diagonal and use the Chinese
remainder theorem off the diagonal. This gives
\[
 \frac1X\sum_{1\le n\le X}W(n)^2
 \ll_B 1+\sum_{q\le X^\lambda}\frac{\log^2 q}{q}
     +\left(\sum_{q\le X^\lambda}\frac{\log q}{q}\right)^2
     +X^{2\lambda-1}\log^2 X
 \ll_B 1+\lambda^2\log^2 X .
\]
Here the implied constants are independent of $\lambda$, by
Chebyshev's bound and partial summation.

Write $B(n)=a y^e$, with $y>0$ integral and $0\le v_q(a)<e$.
Under the condition in the lemma, $\log|a|\le(e-1)W(n)$.
Thus $|a|>X^{1/4}$ occurs on at most
$O_{B,e}(\lambda^2 X+X/\log^2 X)$ such indices.
For each of the remaining $a$ the curve
$B(x)=a y^e$ is absolutely irreducible by Eisenstein at a
simple complex root of $B$. Its degree is $\max(d,e)$ and the
relevant points lie in a square of side $O_B(X^{\max(1,d/e)})$.
The uniform Bombieri--Pila bound \cite[Thm.~1]{BP} gives
$O_{B,e}(X^{1/e+1/8})$ integer points per curve. The number
of such curves is at most $2X^{1/4}$. Their contribution is
$o(X)$, proving the lemma.
\end{proof}

\noindent
The square in the estimate is useful. A first moment would only give
an error of order $\lambda X$, the same size as the supply of
large primes on the next page.
\clearpage

\begin{thm}\label{th:orbits}
If the inertia groups at two finite branch values in distinct
Galois orbits admit generators $\tau_1,\tau_2$ that do not commute,
the conclusion of Theorem~\ref{th:rational} holds unconditionally.
The generators may be chosen up to independent conjugacy in $G$.
\end{thm}
\begin{proof}
Keep the enlarged $k$, and use the polynomials $F_1,F_2,F$ from
\S\ref{sec:fixed}. Now $F_1\ne F_2$. The subgroup of
$\langle\tau_2\rangle$ centralizing $\tau_1$ has some index
$e\ge2$ in $\langle\tau_2\rangle$. Thus $\tau_2^v$ fails to
commute with $\tau_1$ exactly when $e\nmid v$.

For a small fixed $\lambda>0$ count pairs $(n,p)$ with $1\le n\le X$,
$X^{1-\lambda/2}<p\le X$, and $p\mid F_1(n)$. Use only primes
splitting completely in $k$. Each such prime has $\deg F_1$
roots for large $X$. By Chebotarev and partial summation the count is
\[
 \frac{\deg F_1}{[k:\Q]}\,X\log\bigl(1/(1-\lambda/2)\bigr)+o(X).
\]
The total error from counting roots in integer intervals is
$O_t(\pi(X))$. Discard any zeros of $F$ and any pair with
$p^2\mid F_1(n)$. This costs $o(X)$ pairs by Hensel's lemma,
summing $O_t(X/p^2+1)$ over the primes in this range.
Any remaining $n$ occurs at most $2\deg F_1$ times by size.
Hence at least $c_t\lambda X$ distinct full unbranched indices
remain for large $X$, for some $c_t>0$ independent of $\lambda$.

Apply Lemma~\ref{lem:second} with $B=F_2$. Choose $\lambda$
sufficiently small and then $X$ sufficiently large. For at least
$c_t\lambda X/2$ of these indices there is also $q>X^\lambda$
with $e\nmid v_q(F_2(n))$. The primes are distinct since their
equality would force them to divide the fixed nonzero resultant of
$F_1,F_2$. Their product exceeds $X^{1+\lambda/2}$.
As in \S\ref{sec:fixed}, choose places to meet the specified
branch values. Specialization inertia at $q$ is now conjugate to
$\langle\tau_2^{v_q(F_2(n))}\rangle$ by \cite[\S2.2]{Legrand}.
The chosen generators still fail to commute.

Drop a small fixed initial fraction of $[1,X]$. The conflict
estimates in \S\ref{sec:fixed} apply with $\lambda/2$ in place
of $\lambda$. The commutator can vary with $n$. All that is
needed in the proof of Theorem~\ref{th:rational} is a separate
nonidentity image at each index. This proves the theorem.
\end{proof}

\noindent
If $F_1=F_2$ the second prime furnished by the lemma could be
the first prime again. This is why the orbit hypothesis matters.

\parthead{A criterion for one branch orbit}\label{sec:powers}

Let $\beta$ be a finite branch value of degree $b\ge2$ with
primitive irreducible polynomial $B$ and inertia generator $\tau$.
Set $e=\ord(\tau)$ for a bound over $k$. For a bound over
$k^{\rm ab}$, assume $\tau$ is noncentral and use instead the
order $e$ of its image in $G/Z(G)$. Both choices give $e\ge2$.

\begin{prop}\label{prop:powers}
If $e\ge b-1$ or $e\ge(3b+1)/4$, a single set of positive lower density gives
degree at least $2^{|J|}$ for all finite subsets $J$ and all
point choices over the indicated base. This uses classical results.
\end{prop}
\begin{proof}
By \cite[p.~427]{DZ1}, for each large $X$ there are $\gg_B X$
primes $p>X$ dividing some $B(n)$ for $1\le n\le X$, with no
condition on multiplicity. For $b=2$ we can take multiplicity
one by \cite[Lemma~2.1]{HO}. Suppose $b\ge3$ and put
$h=\min(b-1,\lceil(3b+1)/4\rceil)$.
We claim that only $o(X)$ indices have any $p>X$ with
$p^h\mid B(n)$.

Fix $Y>b$ beyond the bad primes of $B$. For each $l\le Y$
prescribe a valuation $v_l$ and a residue class modulo
$l^{v_l+1}$ forcing exactly this valuation of $B(n)$.
Combine these into $n=u+Mz$, where
$M=\prod_{l\le Y}l^{v_l+1}$. Write
\[
        D=\prod_{l\le Y} l^{v_l},\qquad B_*(z)=B(u+Mz)/D .
\]
This polynomial has integral coefficients, is irreducible over
$\Q$, and is a unit in value at every $l\le Y$. At any $l>Y$
it is nonzero modulo $l$, has degree less than $l$, and has at
most $b$ roots modulo $l^h$ by Hensel's lemma. Thus there is
no fixed prime divisor. Primitivity also follows from these facts.

By Reuss \cite[Thm.~2]{R} for $h=b-1$, or Browning
\cite[Thm.~9.1]{X} otherwise, after changing the sign if necessary,
the relative density of $n$ in this class for which $B_*(z)$
is $h$-free is at least
\[
           \prod_{l>Y}(1-b/l^h)\ge1-\sum_{l>Y}b/l^h .
\]
For $X>Y$, any $p>X$ with $p^h\mid B(n)$ also divides
$B_*(z)$ to at least that power. Truncating the prescribed
valuations at a fixed height gives finitely many disjoint
classes. The proportion omitted tends to zero with the height,
since a nonzero polynomial has only finitely many roots in
each $\Z_l$ and singletons have Haar measure zero.
First take $X$ to infinity, then the valuation cutoff, then
$Y$. This proves the claim, even with fixed prime divisors.

\clearpage
\noindent
Each discarded index costs $O_B(1)$ primes above $X$ by size,
and the same applies to the $o(X)$ failures of full specialization.
At $\gg_t X$ different indices we can now choose a prime $p>X$
with $0<v_p(B(n))<e$. In the quadratic case the same inequality
follows from the valuation-one assertion. At such a prime the
image of inertia is nontrivial, or noncentral for the second
choice of $e$, by the power form of specialization inertia.

For the assertion over $k$ a single prime suffices. Work in
blocks $[\delta X,X]$ as in \S\ref{sec:fixed} for a sufficiently
small fixed $\delta>0$. Discard current candidates whose prime
divides $F(m)$ for an earlier member $m$, where $F$ is the full
branch polynomial. There are $O_t(1)$ discards per such $m$.
Indeed $|F(m)|\ll_t X^r$ has boundedly many prime divisors
above $X$, and each prime hits at most $r$ current indices.
Choose the block ratio large enough, then select an independent
subset within each block as before. Process the selected indices
in increasing order. At each step some inertia element acts
nontrivially while fixing all earlier selected fields. Its
conjugates move any specified point by transitivity. This proves
the bound for every finite subset, with no restriction on the
action at future indices.

For the assertion over $k^{\rm ab}$ select a smaller prime as in
\S\ref{sec:fixed}. To see that the choice of branch for that
prime causes no loss, for each $1\le v<e$ fix a finite inertia
generator not commuting with $\tau^v$. One exists since the
finite generators generate $G$. Choose $\lambda$ small enough
for the exceptional sets for \emph{all} these generators together
to cost less than half the supply. Use the generator corresponding
to the actual valuation at the large prime. The bounded conflict
and commutator arguments now apply verbatim.
\end{proof}

\heading{The quartic case}
For a branch orbit of degree four, inertia of order three suffices
over $k$, and also over $k^{\rm ab}$ if noncentral. The recent
quartic squarefree estimate \cite{O} would give the same result
for order two, by taking $h=2$ in the proof. The manuscript's first theorem gives $h=b-2$ for $4\le b\le8$.
Its all-degrees corollary and accompanying Lean statement
\cite{PF} include every $b\ge4$, since $b-2\ge (3b+1)/4$
already for $b\ge9$. These are
power-free bounds at exponent $b-2$, which gives squarefree
values only for $b=4$. We keep this input separate. For the icosahedral
example one can do even better, as the next section shows.

\parthead{Nonsolvable monodromy}\label{sec:non}

There is a different classical route when $G$ is nonsolvable. It
works with arbitrary branch values and gives joint disjointness
over the maximal solvable extension. Return to the original constant
field $k$ in \S\ref{sec:geometry}. Write $k^{\rm sol}$ for the
compositum of the finite solvable Galois extensions of $k$, and
$T$ for the last term of the derived series of $G$. Thus $T$ is
perfect, $G/T$ is solvable, and $T\ne1$.

\begin{thm}\label{th:sol}
There is a set $\calS$ of full indices of positive lower density
such that, for every finite $J\subset\calS$,
\[
 \Gal\bigl(k^{\rm sol}L_J/k^{\rm sol}\bigr)=\prod_{n\in J}T
 \quad\text{under restriction},\qquad
 [k^{\rm sol}(P_n:n\in J):k^{\rm sol}]=a^{|J|},
\]
where $a\ge2$ is the orbit size of $T$ on the letters. Thus
Theorem~\ref{th:rational} holds also in this case.
\end{thm}

\heading{A uniform bound on repetitions}
For a fixed quotient cover of $L/k(t)$ with nonsolvable group
$H$, each fixed full specialization field occurs at only boundedly
many positive integers. Indeed its curve has at least three
geometric points above infinity. The inertia there is cyclic and
a cyclic subgroup of index at most two would make $H$ solvable.
On removing that fibre the curve is affine and finite over
$\A^1_k$. Choose affine generators integral over $k[t]$.
Over any full specialization field $M$ the points above integers
giving $M$ have coordinates integral outside a fixed finite set
of places of $k$ and those above them in $M$, by the monic
relations of the generators. Now $[M:k]=|H|$ is fixed.
Corvaja and Zannier \cite[Cor.~1]{CZ} give the required uniform
bound on these integral points. See also \cite[Prop.~3.4]{HO}.

For each full index record all subfields of $L_n$ Galois over $k$
with nonsolvable group. These arise by specialization of the
finitely many corresponding quotient covers. Each record has
bounded size, and any entry can occur in only boundedly many
records, by the preceding paragraph. Thus we may select a set of
positive lower density with pairwise disjoint lists of entries.
Indeed process the full indices in increasing order and skip any
sharing an entry with a previously chosen one. Each chosen index
accounts for at most a fixed number of skips, and the full indices
have density one.

\noindent
The common subfields that we have ruled out are defined over
$k$. We must still rule out intersections over $k^{\rm sol}$.
This distinction matters when $G$ has solvable quotients.
\clearpage
\begin{proof}[Completion of the proof of Theorem~\ref{th:sol}]
Write $\Gamma=\Gal(\ol\Q/k)$ and
$\Delta=\Gal(\ol\Q/k^{\rm sol})$. Let $\phi_i:\Gamma\to G$
be a selected specialization. Then $\phi_i(\Delta)=T$.
Indeed the maximal solvable subextension in $L_i$ is the fixed
field of $T$, since every finite subextension of $k^{\rm sol}/k$
that is Galois has solvable group.

Suppose for two selected indices $i,j$ that the images of
$\Delta$ in $T\times T$ do not fill the product. By Goursat's
lemma there is a common nontrivial quotient with the two induced
maps identical. Pass to a simple quotient $S$ of it. This group
is nonabelian by perfectness. We obtain
\[
   \psi=\pi_i\phi_i|_\Delta=\pi_j\phi_j|_\Delta:
                  \Delta\twoheadrightarrow S .
\]
Although $\ker\psi$ need not be normal in $\Gamma$, take its core
\[
               C=\bigcap_{\gamma\in\Gamma}\gamma(\ker\psi)\gamma^{-1}.
\]
Since $\Delta\cap\ker\phi_i$ and $\Delta\cap\ker\phi_j$ are normal
in $\Gamma$ and contained in $\ker\psi$, both lie in $C$.
Consequently $R=\Delta/C$ is finite and maps onto $S$.

Conjugation on $R$ gives a single map
$\theta:\Gamma\to\Aut(R)$. It factors through \emph{each} of
$\phi_i,\phi_j$. Indeed, for $g\in\ker\phi_i$ and $x\in\Delta$
one has $[g,x]\in\Delta\cap\ker\phi_i\subset C$, and similarly for
$j$. The image of $\Delta$ is $\operatorname{Inn}(R)$, which still
maps onto $S$ because the centre of $R$ maps into the trivial
centre of $S$. Thus the field fixed by $\ker\theta$ is a common
nonsolvable Galois subfield over $k$, contrary to selection.
This proves pairwise disjointness over $k^{\rm sol}$.

For finitely many indices argue by induction. Failure at the
next step gives a common simple quotient of $T$ and a product of
earlier copies of $T$ by the same lemma. It is again nonabelian.
The commuting normal images of the factors imply the map from
the product factors through a single earlier copy. This contradicts
pairwise disjointness. The full product therefore acts on the
chosen tuple, with orbit size $a^{|J|}$. Normality of $T$ makes
all its orbits equicardinal and faithfulness gives $a\ge2$.
\end{proof}

\noindent
In particular, for a perfect group the original full fields are
jointly linearly disjoint over $k$. For example, take a regular
$A_5$-cover and replace $t$ by $au+b$ with integers $a>0$ and $b$.
The geometric group is unchanged, so a positive proportion of
the terms of each such progression suffice. This does not assert
joint disjointness of every term of a progression.
\heading{Checking the descent step}
In \texttt{SolvableBase.lean}, $R$ is represented by the functions
$\gamma\mapsto\psi(\gamma x\gamma^{-1})$ for $x\in\Delta$.
Right translation gives $\theta$. The lemmas \texttt{common},
\texttt{project\_surj} and \texttt{project\_mul} check the two
factorizations and the surjection from $\theta(\Delta)$ onto $S$
under the indicated action identities. The integral-point theorem
and the identification of the Galois images are external inputs.

\parthead{After adjoining all nilpotent extensions}\label{sec:nil}

Write $k^{\rm nil}$ for the compositum of the finite nilpotent
Galois extensions of $k$, and $T_\infty$ for the stable term of
the lower central series of $G$. Thus
$[G,T_\infty]=T_\infty$, and $G/T_\infty$ is the largest nilpotent
quotient of $G$. The following group argument requires no arithmetic
hypothesis.

\begin{lem}\label{lem:nil}
Let $M_i/k$ be pairwise linearly disjoint finite Galois extensions
with group $G$. For every finite set $J$ of indices,
\[
       \Gal(k^{\rm nil} M_J/k^{\rm nil})
                   \simeq\prod_{i\in J} T_\infty
\]
by restriction, where $M_J$ denotes the compositum.
\end{lem}

\begin{proof}
Put $\Gamma=\Gal(\ol\Q/k)$ and $\Delta=\Gal(\ol\Q/k^{\rm nil})$.
Write $\phi_i$ for the quotient maps to $G$. Each projects $\Delta$
onto $T_\infty$, since finite products, subgroups and quotients of
finite nilpotent groups are nilpotent.

Fix $i\in J$. For $U\subset J\setminus\{i\}$ let $B(U)$ be
the image under $\phi_i$ of
$\Delta\cap\bigcap_{j\in U}\ker\phi_j$. We have just seen that
$B(\varnothing)=T_\infty$. Suppose $B(U)=T_\infty$ and take
$j\in J\setminus(U\cup\{i\})$. For any $g\in G$ and $t\in T_\infty$
we can choose elements
\[
   \gamma\in\ker\phi_j,\quad\phi_i(\gamma)=g,\qquad
   \tau\in\Delta\cap\bigcap_{\ell\in U}\ker\phi_\ell,\quad
   \phi_i(\tau)=t.
\]
The first choice uses pairwise disjointness, the second induction.
By normality $[\gamma,\tau]$ belongs to the intersection defining
$B(U\cup\{j\})$, with image $[g,t]$ at $i$. Since these commutators
generate $T_\infty$, we retain $B(U\cup\{j\})=T_\infty$.

This isolates any prescribed element at $i$ while fixing all the
other fields in the list. Multiplying the resulting elements
over $i$ gives the entire product.
\end{proof}

\heading{Formal check}
Theorem \texttt{Restriction.joint} in \texttt{Joint.lean} proves
this induction and tuple assembly. Its generation hypothesis
uses products of commutators, sufficient since their inverses
are positive powers in a finite group. It also applies to the
last step of \S\ref{sec:non}, with $T$ in place of both
$G$ and $T_\infty$ after passing to the solvable base.

\heading{Application}
The original fields need only be pairwise linearly disjoint.
After passing to the nilpotent base, the remaining groups are
independent. For example if $G=S_3$, the stable term is $A_3$,
giving a full product of cyclic groups of order three. A dihedral
group of order eight is nilpotent, so its stable term is trivial.

\clearpage
\begin{thm}\label{th:nil}
Suppose every finite branch value has degree at most three,
or assume rational $abc$. One can select a single positive-lower-density set of full
indices such that the $L_n/k$ are pairwise linearly disjoint.
Consequently they satisfy Lemma~\ref{lem:nil} and
\[
 [k^{\rm nil}(P_n:n\in J):k^{\rm nil}]
                        =a_\infty^{|J|}
\]
for every finite subset, where $a_\infty$ is the orbit size of
$T_\infty$. In particular exponential growth over $k^{\rm nil}$
holds exactly when $G$ is nonnilpotent.
\end{thm}

\begin{proof}
First enlarge $k$ to a finite Galois field containing all branch
values. Pairwise disjointness and fullness there imply both
properties over the original $k$, by comparing degrees. The
conclusion over $k^{\rm nil}$ will use the lemma over the original
field.

Let $F$ be the product of the distinct primitive irreducible
polynomials over $\Q$ of the finite branch values.
We may keep a set of full unbranched integers of positive lower
density on which
\[
   v_p(F(n))\le1\quad(p>Y),\qquad v_p(F(n))\le B\quad(p\le Y)
\]
for suitable fixed $Y,B$. To see this, put all bad primes,
including divisors of pairwise resultants, below $Y$. Up to $N$,
summing $O_t(N/p^2+1)$ over $Y<p\le N$ costs
$O_t(N/Y)+o(N)$ by Hensel's lemma. For $p>N$ no square can
divide a nonzero linear factor for large $N$. For higher degrees
the corresponding cost is $o(N)$ per factor by Granville
\cite[Thm.~8]{Granville} under rational $abc$ and the classical
quadratic estimate \cite[Lemma~2.1 and proof]{HO}. Finally take
$Y$ large and then $B$ large as in \S\ref{sec:powers}.
The same argument is unconditional through degree three.

For each nontrivial Galois quotient cover form the subproduct
$F_0$ of $F$ corresponding to its finite branch values, taking
each whole rational orbit that meets them. It has positive degree
by Riemann--Hurwitz. For $p>Y$, some place above $p$ ramifies in
the quotient field at $n$ exactly when $p\mid F_0(n)$. In fact
we can choose a place meeting the specified conjugate by Galois
symmetry, and the valuation is one. The converse follows from
specialization inertia. Thus the field determines $|F_0(n)|$
up to a bounded list of factors from $p\le Y$. It occurs at
boundedly many retained indices because the polynomial is
nonconstant.

Record all nontrivial Galois subfields at each retained index.
The preceding argument bounds repetitions across all lists.
Select indices greedily as in \S\ref{sec:non}. Disjoint lists give
pairwise disjointness. Apply Lemma~\ref{lem:nil} and transitivity.
If $G$ is nilpotent, even the unselected unbranched fields are
nilpotent over $k$, so only finitely many branched indices can
contribute over $k^{\rm nil}$.
\end{proof}

\parthead{An equivalent test on polynomial values}\label{sec:test}
Fix a primitive irreducible $B\in\Z[T]$ of degree $b\ge2$.
For a prime $\ell$ let
\[
  A_{B,\ell}(N)=\#\{p>N:\ p\text{ prime and }
       \ell\nmid v_p(B(n))\text{ for some }1\le n\le N\}.
\]
The threshold is exactly $N$. No prime tuple hypothesis and
no requirement that any individual value be squarefree appear here.

\begin{thm}\label{th:test}
The ordinary strong diversity conjecture for all maps in the
introduction is equivalent to
\[
       A_{B,\ell}(N)\gg_{B,\ell} N
              \qquad\text{for every such }B\text{ and every prime }\ell .
\]
For each such pair separately, the bound is equivalent to
strong diversity for $y^\ell=B(t)$.
\end{thm}
\begin{proof}
Take the smooth projective model of the radical cover. It is
geometrically integral by Eisenstein at a root, and the roots are
nonrational branch values. Write $K_N$ for its chosen point field
compositum as before. By adjoining the $\ell$-th roots of unity,
of the signs and of every prime occurring to a power not divisible
by $\ell$ in some $B(n)$ we get
\[
       \log_\ell[K_N:\Q]\ \le\
          A_{B,\ell}(N)+\pi(N)+O_\ell(1).
\]
Hence strong diversity for these covers forces the displayed
bound since $\pi(N)=o(N)$.

In the other direction suppose a map has any finite nonrational
branch value with polynomial $B$. Take a prime $\ell$ dividing
the inertia order there. Each of the counted primes yields
nontrivial inertia, since its intersection multiplicity is not
divisible by $\ell$. The argument in \S\ref{sec:abc} gives the
ordinary exponential bound. Indeed each index costs $O_B(1)$
primes above $N$, and each such prime meets only $O_t(1)$ indices.
This applies to the radical cover itself. For rational branch
values use Theorem~\ref{th:rational}. This proves both assertions.
\end{proof}

\heading{A quantitative converse}
Even before assuming any lower bound, Kummer theory gives
\[
 \frac{A_{B,\ell}(N)}{b}
 \ \le\ \log_\ell[K_N:\Q]
 \quad\text{for large }N\quad (y^\ell=B(t)).
\]
Indeed in the matrix $(v_p(B(n))\bmod\ell)_{n,p}$ with
$1\le n\le N$ and just the counted columns, each column has at
most $b$ nonzero entries. Each row has at most $b$ by size.
A basis of rows must cover all the columns, hence the rank is
at least $A_{B,\ell}(N)/b$. Valuations at primes over
$p>N$ in $\Q(\mu_\ell)$ preserve the entries once $N>\ell$.
The Kummer degree over this larger base therefore gives the
bound over $\Q$.

\parthead{How much of the rational inequality suffices?}\label{sec:rad}

Here is a direct route from the statement in project 11 to the
prime supply in \S\ref{sec:abc}. It gives a numerical lower bound
and allows us to specify a single exponent for each polynomial.
We use the polynomial descent of Langevin \cite[Thm.~8]{La}.
The treatment of degrees two and three in \S\ref{sec:abc} is
already unconditional.

\begin{prop}\label{prop:rad}
Let $B$ be as in \S\ref{sec:test}, of degree $b\ge4$. Assume
rational $abc$. For at least
\[
              \left(\frac{b-3}{b-2}-o(1)\right)N
\]
integers $1\le n\le N$ there is some $p>N$ with $v_p(B(n))=1$.
Consequently the number of distinct such primes is at least
$((b-3)/(b(b-2))-o(1))N$. In particular it is at least
$(1/8-o(1))N$ for a quartic.
\end{prop}

\heading{A polynomial with two critical values allowed}
We construct $g\in\Q[T]$ of degree $D>0$ sending all roots of
$B$ to $\{0,1\}$ and having all finite critical values in that
set. Start with the identity map and the Galois-stable set $E$ of
roots. Whenever we postcompose by a polynomial $f$ over $\Q$,
replace $E$ by $f(E)$ together with the finite critical values of
$f$. By the chain rule the set still contains every required value.

If some member of $E$ has maximal degree $m>1$ over $\Q$, take
$f$ to be its minimal polynomial. Its critical points have degree
at most $m-1$. The images of the old points cannot increase in
degree, and one entire orbit of maximal degree maps to zero.
The pair consisting of the maximal degree and the number of points
of that degree decreases lexicographically. We reach a rational set.

An affine change puts the set into $[0,1]$. Include $0,1$ in it.
For an interior point $c=a/(a+d)$ with positive integers $a,d$ use
\[
                f(x)=\frac{x^a(1-x)^d}{c^a(1-c)^d}.
\]
It maps $[0,1]$ into itself, has finite critical values among $0,1$,
takes both endpoints to zero and takes $c$ to one. Thus the set
shrinks while retaining the endpoints. This finishes the construction.

Since every zero of $g'$ lies over $0$ or $1$, the polynomial
$g(g-1)$ of degree $2D$ has exactly $D+1$ distinct zeros.
Indeed a root of multiplicity $h$ contributes $h-1$ to the degree
$D-1$ of the derivative $g'$. Its squarefree part over $\Q$ is
therefore proportional to $BC$ with $C\in\Z[T]$ of degree $D+1-b$.

\clearpage
\heading{One application of the inequality}
Write $g=A/M$ with $A\in\Z[T]$ and $M$ a positive integer.
For large $n$ rearrange $A(n)+(M-A(n))=M$ into a sum of two
positive integers equal to a third, and divide by the common
divisor. That divisor divides $M$, so the largest term is
$\gg_B n^D$. The radical of the product of the three terms is
$\ll_B \rad(|B(n)|) n^{D+1-b}$ by the factorization just proved.
Here we absorb the fixed denominators, contents and primes dividing
$M$ into the constant. Using exponent $1+1/(j+1)$ gives
\[
    \log\rad(|B(n)|)\ \ge\
      \left(b-1-\frac{D}{j+2}\right)\log n - O_{B,j}(1).
\]
This step uses only positive coprime summands in $\Z$.

\heading{Charging the failures to small primes}
Put $V(n)=\sum_{p\le N,\ p\mid B(n)}\log p$ and let $\nu(p)$
count the roots of $B$ modulo $p$. Then
\[
 \sum_{1\le n\le N}V(n)
     =N\sum_{p\le N}\frac{\nu(p)\log p}{p}+O_B(N)
     =(1+o(1))N\log N .
\]
The first equality counts each root class with error at most one
and uses $\sum_{p\le N}\log p=O(N)$. At all good primes $\nu(p)$
counts fixed points of Frobenius on the roots. The average over the
Galois group is one by transitivity and Burnside's lemma. Chebotarev
and partial summation give the second equality.

If $n$ fails the conclusion then every prime divisor above $N$
appears at least twice. Hence
$2\log\rad(|B(n)|)\le \log|B(n)|+V(n)$.
For any fixed $0<\delta<1$, each failure with $\delta N\le n\le N$
therefore costs
\[
             V(n)\ge\left(b-2-\frac{2D}{j+2}\right)
                       \log N-O_{B,j,\delta}(1).
\]
For positive coefficient the upper density of failures is at most
$\delta+1/(b-2-2D/(j+2))$. Let $\delta$ decrease to zero, then
let $j$ increase. This gives the asserted proportion. Each $p>N$
hits at most $b$ indices, giving the count of distinct primes.
\hfill$\square$

\heading{A finite choice}
For positivity alone take $j=4D$. Already in degree four the lower
density of successful indices is at least $1/3$. The corresponding
constant in project 11 is $T_3(12j+90)$, where $T_0(x)=x$ and
$T_{i+1}(x)=2^{T_i(x)}$. No uniformity as $j$ varies is required.

\heading{An integer check of the last estimate}
Write $L=\lfloor\log_2 N\rfloor$, $R_n=\lfloor\log_2\rad(|B(n)|)\rfloor$,
and $V_n=\lceil V(n)/\log 2\rceil$. For $j=4D$ and some fixed
integer $E\ge0$, rounding gives
\[
 4bL\le4R_n+5L+E\quad(n\ge N/32),\qquad
 2R_n\le bL+V_n+E\quad\text{on failures}.
\]
For $L\ge96E$ and $32\sum V_n\le33LN$, the lemma
\texttt{quarter} in \texttt{Budget.lean} checks that at least
$N/4$ indices succeed from these hypotheses. The first moment
above supplies the second condition for large $N$. This finite
implication uses no limiting operations.

\parthead{What the argument adds}\label{sec:scope}
The exponential assertion is Schinzel's conjecture as stated in
\cite[Conj.~1.5]{BL}. For rational branch values Dvornicich and Zannier
\cite[p.~202]{DZ2} proved it when some prime divides the order
of $G$ exactly once and $G$ has no normal subgroup of that index.
Their observation on quotients extends this range. For example
their argument already covers many symmetric and alternating groups.
No such prime is available for a nonabelian group of prime-power
order. The two-prime argument needs only a nontrivial commutator.
It proves the simultaneous assertion of Theorem~\ref{th:rational}
even for nonnormal point fields. It does not in general assert
that the selected fields are linearly disjoint.

\heading{What the classical arguments cover}
The rational case uses no power-free value theorem.
Section~\ref{sec:orbits} works for any two distinct finite branch
orbits with noncommuting inertia, even when the degrees are large.
Section~\ref{sec:powers} handles a single orbit subject to an
order condition. Section~\ref{sec:non} dispenses with all the
branch conditions in the nonsolvable case by working with
subfields over the constant field. These arguments do not
establish the general nonrational case without a further input.
For instance the basic problem for quadratic covers
$y^2=B(t)$ with $B$ irreducible of large degree is still present.

\heading{Quantifiers}
An exponential bound on a shifted interval also appears in
D\`ebes \cite[Thm.~1]{D}. There the length is fixed first
and the starting point must be sufficiently large in terms of
that length. Here a single positive-density set works at all
cutoffs from the beginning of the sequence. Weak diversity asks
instead for linearly many distinct fields. In particular, in
\S\ref{sec:non} we use a classical input for weak diversity and
add a group argument to control the degree of the compositum.
Section~\ref{sec:nil} gives the corresponding result over all
nilpotent extensions. No priority claim is intended.

\heading{The formal input}
For rational $abc$, the December source \cite{AAC} offers the Lean
target \file{11}{AbcInequalityRationals}\texttt{.Statement}.
For each $j\ge0$ the exponent is $1+1/(j+1)$ with a specified
constant. Choose $1/(j+1)<\varepsilon$. Since the product of
distinct prime divisors is at least one, increasing the exponent
gives the exact hypothesis in \S\ref{sec:abc}. See also
\href{https://math.mit.edu/~drew/alpoge-anon-claude/bridges/index.html}{Sutherland's Lean implications}
and the separate \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/ComparatorChallenges/EffectiveABC.lean\#L59-L69}{OpenAI statement}.
We checked the project 11 solution export with \texttt{nanoda}
and its comparison to the challenge with \texttt{con-ron}.
Theorem~\ref{th:rational} is independent of these inputs.

Six Lean files test steps of our argument. Besides those discussed
in \S\S\ref{sec:block}, \ref{sec:comm}, \ref{sec:non},
\ref{sec:nil} and~\ref{sec:rad},
\texttt{Triangular.lean} checks the two congruences and ordering
in \S\ref{sec:triangular}. With integral coordinates after scaling,
branch values in $[-H,H]$ and $H>0$, it uses $n>4H^2+H$ and
$pq>8Hn$. The deductions from geometric hypotheses to growth of
field degree remain written proofs.

\heading{Research status}
The proofs await independent review.
OpenAI's Codex primarily contributed research, code, computation and drafting.

\clearpage
\pdfbookmark[1]{References}{refs}
\begingroup\small\raggedright

\endgroup
\end{document}